\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,67,107}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sequential fat-shattering and the local query complexity of offline convex optimization},pdfauthor={Xuyang Peng}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\Qd}{Q_{\mathrm{det}}}
\newcommand{\Qr}{Q_{\mathrm{ran}}}
\newcommand{\fat}{\mathrm{fat}}
\newcommand{\Lip}{\mathcal F}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ball}{B_\infty}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\title{Sequential fat-shattering and the local query complexity\\ of offline convex optimization}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
When can one minimize an unknown convex Lipschitz function to any prescribed accuracy in a uniformly bounded number of local queries? For a bounded convex decision set and a bounded convex symmetric set of slopes, we prove that this is possible exactly when the associated linear class has finite sequential fat-shattering dimension at every positive scale. The criterion is the same for deterministic first-order methods and for randomized algorithms that can inspect the entire germ. For a Banach unit ball with its own norm it is superreflexivity. We answer a question of Sridharan by exhibiting a separable reflexive space whose ordinary fat-shattering dimension is $O(\alpha^{-2})$ at margin $\alpha$, yet no finite budget suffices at any error below $1/2$ on its unit ball.

A shattered tree of depth $D$ at a fixed gap $\gamma$ forces $\Omega(D^{1/3})$ randomized queries at error $\gamma/4$ for a single unknown function. We sample a path, average its signed affine losses in blocks, and count the possible sequences of prefixes that determine the replies. A complementary max-regret bound gives $\Qd(\eps)=O_\eps((1+\Qr(\eps/8))^3)$ for the deterministic and randomized query budgets at fixed accuracy. The exponent three is sharp on compact symmetric polytopes. At exactly the same tolerance the randomized cost can stay bounded while the deterministic cost diverges.
\end{abstract}

\section{Introduction}

An algorithm is given a convex set of feasible decisions and a bound on the slopes of a convex function. At each point it visits it may inspect the function on an arbitrarily small neighborhood. How many visits does it take to find a point within $\eps$ of the infimum? In this offline problem every reply must come from the same function, fixed before the algorithm draws any random bits.

Srebro and Sridharan \cite[Theorem~1 and Section~5]{SS} gave a lower bound in terms of the ordinary fat-shattering dimension of the linear pairing between decisions and slopes. They asked whether the same dimension also controls the cost from above. Sridharan \cite[Section~10.1.2, Question~3]{S} asked for a bound by the dimension at a constant multiple of the target accuracy. The literal inequality already encounters a logarithmic loss in low dimensions, as pointed out by Bullins, Guzm\'an, Mart\'inez-Rubio and Molina \cite[Appendix~A]{BGMM}. A more basic question survives any such loss. If the linear class has finite ordinary fat-shattering dimension at every positive scale, does a finite query budget exist at each accuracy?

We give a negative answer, even when both sets are the full unit balls of a separable reflexive space and its dual. The correct criterion uses \emph{sequential} fat-shattering. In a sequential test, the slope used next may depend on the outcomes of the preceding tests. This dependence is natural for online learning. Its relevance to a lower bound for one fixed objective is less evident. A slope deep in a tree can reveal all the preceding outcomes in a single oracle answer. Controlling this information turns out to be essential also for understanding the advantage of randomization.

\subsection{Model}

Let $B$ be a real Banach space, $W\subset B$ a nonempty bounded convex set, and $X\subset B^*$ a nonempty norm-bounded convex set with $X=-X$. Normalize
\[
 \sup_{x\in X,\,w\in W}|x(w)|\le1,\qquad
 p_X(v)=\sup_{x\in X}x(v).
\]
Write $\Lip(W,X)$ for the convex functions $f:W\to\R$ satisfying
$|f(w)-f(u)|\le p_X(w-u)$. The sets need not be compact or closed. Our lower bounds use slopes in $X$ itself. The unit-ball counterexample takes $\overline{\mathcal H}=\mathcal H=W$ for the query and comparison sets of \cite{S} and $X=B_{B^*}$.

Two functions have the same \emph{germ} at $w$ if they agree on some relative norm neighborhood of $w$ in $W$. A local oracle gives the same reply in this case. We use the neighborhood formulation of \cite[Definition~1 and Figure~1]{SS}, also described after Definition~39 of \cite{S}.\footnote{For continuous functions the displayed limit in that definition tests equality of point values. The neighborhood formulation admits the first-order example given there. Our lower bounds apply to both readings.}
The entire germ supplies the most informative local oracle. A first-order reply consists of $f(w)$ and a supporting slope $x$ in $K=\overline X^{\,w^*}$, so that $f(u)\ge f(w)+x(u-w)$ on $W$. Such slopes exist and can be chosen locally (Section~\ref{sec:game}).

Algorithms query adaptively in $W$. They succeed if their output $\widehat w\in W$, possibly unqueried, satisfies $f(\widehat w)\le\inf_W f+\eps$.
For deterministic germ algorithms, $\Qd(\eps)$ is the least worst-case cost guaranteeing success. For randomized germ algorithms, $\Qr(\eps)$ is the infimum of the worst-case expected cost subject to success probability at least $2/3$ on each input. Cost and success must be measurable in the seed for each input. We count only queries and allow unrestricted computation and exact reals. Our deterministic upper bounds allow any valid first-order replies. Our randomized algorithms use a fixed local choice of supporting slope and finitely many random bits, possibly depending on dimension and tolerance.

The associated linear class on $X$ is $\{x\mapsto x(w):w\in W\}$. For $\gamma>0$ write $d(\gamma)$ for its sequential fat-shattering dimension in the \emph{gap} convention. A depth-$D$ binary tree has a slope $x_i\in X$ and a midpoint $b_i\in\R$ at each node of level $i$, both functions of the preceding signs $\sigma_{<i}$. It is shattered at gap $\gamma$ if for every path $\sigma\in\{-1,1\}^D$ some $u\in W$ satisfies
\begin{equation}\label{eq:witness}
 \sigma_i\big(x_i(u)-b_i\big)\ge\gamma/2\qquad(1\le i\le D).
\end{equation}
Then $d(\gamma)$ is the supremum of such depths, possibly infinite. Requiring the labels to depend only on $i$ gives ordinary fat-shattering. We denote this last dimension at \emph{margin} $\alpha$ by $\fat_\alpha$, so its gap is $2\alpha$. We use natural logarithms except where the base is indicated.

\subsection{Results}

\begin{main}[Finiteness]\label{thm:A}
For any such pairing the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Qr(\eps)<\infty$ for every $\eps>0$.
\item $d(\gamma)<\infty$ for every $\gamma>0$.
\item Deterministic first-order optimization has finite worst-case cost for every $\eps>0$.
\item The deterministic minimax regret over $T$ rounds of the online linear game is $o(T)$. Each decision in $W$ precedes its loss in $X$, with the best fixed decision as comparator.
\end{enumerate}
The equivalence persists if the objectives in \textup{(i)} and \textup{(iii)} are restricted to finite affine maxima with slopes in $X$, or to restrictions of convex Fr\'echet $C^\infty$ functions on $B$ with gradients in $X$ and no uniform bounds on higher derivatives.
\end{main}

On $W=B_B$, $X=B_{B^*}$ these conditions characterize superreflexivity of $B$. Section~\ref{sec:ordinary} gives two counterexamples to sufficiency of ordinary fat-shattering. The elementary one, built from initial segments in $c_0$, has $\fat_\alpha\le4/\alpha^2$ for every $\alpha>0$ and $\Qr(1/4)=\infty$. The reflexive example uses two results of James \cite{James72,James} and has $\Qr(\eps)=\infty$ for all $0<\eps<1/2$.

\begin{main}[Query bounds]\label{thm:B}
There is a universal constant $C$ such that for $0<\eps\le1$,
\begin{align}
 d(\gamma)&\le \frac{C}{(\gamma/2-\eps)^2}\big(1+\Qr(\eps)\big)^3
       &&(2\eps<\gamma\le2),\label{eq:lower}\\
 \Qd(\eps)&\le C\left(1+\frac{d(\eps/4)}{\eps}\log\frac e\eps\right).
 \label{eq:upper}
\end{align}
If $d(s)\le A s^{-p}$ for $0<s\le 2$, with $A\ge1$ and $p>1$, then
$\Qd(\eps)\le C_p A\eps^{-p}$.
\end{main}

In particular polynomial growth in inverse accuracy is equivalent for the two query budgets and for $d$, uniformly over families of normalized pairings. The power bound comes from an integral estimate that keeps the ratio of horizon to dimension inside the logarithm.

\begin{main}[The advantage of randomization]\label{thm:C}
For every fixed $0<c<1/4$ and $0<\eps\le1$,
\begin{equation}\label{eq:cubic}
 \Qd(\eps)\le C_c\,\eps^{-3}\log(e/\eps)\big(1+\Qr(c\eps)\big)^3 .
\end{equation}
For pairings satisfying Theorem~\ref{thm:A}\textup{(ii)}, this holds for every $0<c<1/2$.

Both of the following phenomena occur on finite-dimensional compact symmetric polytopes, with the sup norm, the full dual unit ball and $\sup_{w\in W}\|w\|_\infty=1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For any fixed $0<\eps\le 1/8$ and $0<c\le1$, there are examples indexed by $D\to\infty$ with
\[
 d(1)=\Theta(D),\qquad
 \Qd(\eps)=\Theta_\eps(D),\qquad
 \Qr(c\eps)=\Theta_{c,\eps}(D^{1/3}).
\]
\item For any fixed $0<\eps\le1/2$, there are examples with $\Qr(\eps)=O_\eps(1)$ and $\Qd(\eps)\to\infty$.
\end{enumerate}
\end{main}

Thus even at fixed accuracy the power three in \eqref{eq:cubic} is optimal. Part~(b) explains why a change of accuracy appears at all. It uses exact queries to make a very small improvement over a prescribed starting point. Section~\ref{sec:fixed} gives two fixed compact examples. On one, the gap can exceed any prescribed comparison along a sequence. On the other, $\Qd(\eps)=\Qr(\eps)^{3+o(1)}$ as $\eps\downarrow0$ through all positive values.

\subsection{Relation to prior work and proof ideas}

Rakhlin, Sridharan and Tewari \cite{RST10,RST} introduced sequential analogues of classical complexity measures and characterized online learnability for supervised absolute loss. In our linear game a decision precedes the entire loss. Srebro, Sridharan and Tewari \cite{SST} relate regret rates for convex games to martingale type and mirror descent. We give the short regret argument for this game, including the passage back to actual decisions for noncompact $W$.

Bullins et al.\ \cite[Sections~2--4, 6 and Appendix~A]{BGMM} introduced max-regret and reduced first-order optimization to that game. They proved sequential fat bounds on the game under minimax hypotheses and obtained nearly matching optimization rates for mixed norm balls. Their upper bound uses a capped simplex and an integral of the sequential dimension with a polylogarithmic factor. Under their hypotheses it already gives finite query complexity when all positive-gap depths are finite. Fix the lower cutoff of the integral, let $T$ tend to infinity, then send the cutoff to zero. Here we prove necessity for offline optimization, dispense with the additional minimax and measurable selection hypotheses, and remove the logarithmic loss for power profiles with $p>1$.

Another related integral bound is due to Daskalakis and Golowich \cite[Theorem~5.15]{DaGo} for the cumulative absolute loss of a proper online learner in realizable regression. Their bound carries a polylogarithmic factor in the horizon. Our use of sequential covers in Section~\ref{sec:game} concerns partial binary labels on pairs of losses, with a comparator selected in hindsight.

Mart\'inez-Rubio and Guzm\'an \cite[Appendices~C and H]{MG} proved a sequential lower bound on the movement of nested-set selectors and a distributional local-oracle lower bound in terms of ordinary fat-shattering. The latter uses the string-guessing method of Braun, Guzm\'an and Pokutta \cite{BGP}. A lower bound for an online game or for the movement of a selector leaves open how hard it is to minimize one fixed function.

\paragraph{From a tree to one objective.}
In Section~\ref{sec:lower} we sample a path and take a maximum of averages over successive blocks. The path witness improves all blocks at once. Shifted affine maxima, concentration and local smoothing have been used for independent random directions by Diakonikolas and Guzm\'an \cite[Section~2]{DG}. Our directions depend on the entire earlier path. A reply can require many new blocks to simulate, and the number needed can itself depend on the unseen suffix. We prescribe the successive prefix lengths before estimating probabilities. Summing over these prescriptions gives a bound on total information revealed without a logarithmic loss in depth.

\paragraph{From a tree bound to an algorithm.}
We use the max-regret game of \cite{BGMM}. Section~\ref{sec:game} uses two draws from each conditional law. We predict which draw was played at dates when the two draws have very different losses at a hindsight comparator. A small set of binary prediction rules suffices, even though the comparator is chosen after seeing the whole path. Counting exceptions with their binomial multiplicity gives \eqref{eq:upper} and the pure power estimate. An approximation lemma quantifies the cost of minimax for general $W$.

\paragraph{Sharpness.}
Sections~\ref{sec:paths}--\ref{sec:equal} use the same signed paths for both parts of Theorem~\ref{thm:C}. Large branching lets an adversary cancel all earlier deterministic queries by extending a functional on their span. Adding a small cube around the path hull permits random shifts. We draw on randomized smoothing \cite{DBW} and the use of local smooth approximations in parallel optimization \cite{BJL}. Our bound counts individual queries. Its two ingredients are an estimate for the gradient along one projected step and a sampling bound uniform over differences of path mixtures. Both are independent of the branching. At equal tolerance a different use of the cube, a probe with amplitudes increasing by level, recovers a useful prefix in a constant number of queries.

\section{A distribution on single objectives}\label{sec:lower}

Fix a shattered tree of gap $\gamma$. Each signed affine test on a random path has mean zero at any point fixed before that test, yet the path witness makes every test favorable. We turn this discrepancy into a lower bound. If we want to hide $n$ successive cuts, the offset between consecutive cuts can only be of order $1/n$ at fixed gap. Averaging about $n^2$ tests gives fluctuations of this order. This accounts for the cube in the depth requirement.

\begin{proposition}\label{prop:blocks}
Let $0<t<\gamma/2\le1$ and let $m\ge0$ be an integer. Put
\[
 n=2(m+1),\qquad a=\frac{t}{4n},\qquad
 L=\left\lceil512a^{-2}\log 64\right\rceil .
\]
If $d(\gamma)\ge nL$, there is a finite distribution on maxima of $n+1$ affine functions with slopes in $X$ such that every deterministic algorithm using at most $m$ germ queries satisfies
\[
 \Prob\left\{f(\widehat w)-\min_W f\le\gamma/2-t\right\}\le e^{-n}.
\]
All objectives have the same attained minimum $-\gamma/2+t/4$, which may be disclosed. The distribution can instead be supported on smooth functions as in Theorem~\ref{thm:A}.
\end{proposition}

\begin{proof}
Truncate the tree to $nL$ levels. Draw independent uniform signs $\sigma_i$ and follow the resulting path. Denote its consecutive blocks of $L$ levels by $I_1,\ldots,I_n$. With the predictable labels of \eqref{eq:witness}, put
\[
 Z_j(w)=-\frac1L\sum_{i\in I_j}\sigma_i(x_i(w)-b_i),\qquad
 F_j(w)=Z_j(w)-(j-1)a .
\]
If $w$ is fixed by the first $k<j$ blocks, then for $u>0$,
\begin{equation}\label{eq:concentration}
 \Prob\{|Z_j(w)|\ge u\mid\text{first $k$ blocks}\}
 \le 2\exp(-Lu^2/8).
\end{equation}
Indeed $|b_i|\le1$ since both children have witnesses. Before division by $L$, each summand has conditional exponential moment at parameter $\lambda$ at most $\exp(2\lambda^2)$, by the fresh sign and $|x_i(w)-b_i|\le2$. Iterate this bound through the block and condition back to the given prefix.

\paragraph{The objective and its prefixes.}
Put $b_*=-\gamma/2+t/4$ and define
\[
 f_k(w)=\E_\xi\max\{b_*, F_1(w)+\xi_1,\ldots,F_k(w)+\xi_k\},
 \qquad f=f_n .
\]
Take $\xi_j=0$ for affine maxima. For the smooth version use independent shifts with an even smooth density supported in $[-a/8,a/8]$. This expectation defines a fixed function for each path. In the smooth case it convolves the maximum in its $k$ variable scores with a smooth compactly supported density. The resulting convex function is coordinatewise nondecreasing and $1$-Lipschitz for the sup norm. Its partial derivatives are nonnegative and sum to at most one. The affine slopes belong to $X$ by symmetry and convexity, so the gradient of the composition lies in $X$ as well. In both cases $f_k$ belongs to $\Lip(W,X)$.

At the witness in \eqref{eq:witness} every shifted score is below the floor $b_*$. Conversely $f\ge F_j$ for every $j$, by the mean-zero shifts. Thus success forces
\begin{equation}\label{eq:finaltest}
 F_j(\widehat w)\le-3t/4,\qquad Z_j(\widehat w)\le-t/2\qquad(1\le j\le n).
\end{equation}

\paragraph{How much of the path determines a reply?}
Pad the algorithm to $m$ queries. Starting at prefix length $k=0$, at each query $w$ while $k<n$ extend the prefix to
\[
 j=\max\{k+1\le i\le n:F_i(w)\ge F_{k+1}(w)-a/2\}.
\]
All omitted scores are strictly below score $k+1$ at $w$ even after shifts, with slack at least $a/4$. By continuity and finiteness this comparison holds in a neighborhood, uniformly in the shifts. Hence $f_j$ gives exactly the germ of $f$ there. Record the advance $r=j-k$ and set $k=j$. Stop recording when $k=n$. If $k<n$ after all queries, record one last advance $n-k$ for the output.

An advance $r=j-k\ge2$ at a query requires
\[
 Z_j(w)-Z_{k+1}(w)\ge(r-3/2)a\ge ra/4.
\]
For $w$ fixed by the first $k$ blocks, the conditional probability of this test is at most
\begin{equation}\label{eq:advance}
 4\exp(-La^2r^2/512)\le \exp(-\lambda r),
 \qquad \lambda=La^2/512\ge\log64,
\end{equation}
by testing both absolute values at $ra/8$ in \eqref{eq:concentration}. For an output advance $r=n-k\ge2$, success requires $Z_n(\widehat w)\le-t/2$ by \eqref{eq:finaltest}. Since $ra/8\le t/32$, the same bound applies to this test for a prefix-determined output.

\paragraph{Counting prescriptions.}
The rule defining $j$ looks at future scores. Conditioning on its actual past advances could bias the remaining signs. Instead fix a composition $n=r_1+\cdots+r_q$ into $q\le m+1$ positive integers. Run the deterministic algorithm with replies from $f_{r_1},f_{r_1+r_2},\ldots$ at the successive prescribed endpoints, using the last part for the output only when $q=m+1$. For $q\le m$ run only through query $q$. Extend decision rules arbitrarily on histories where necessary.

In this prescribed run every tested point depends only on the preceding prefix. Each test uses only blocks through the end of its part. On success with the specified actual advances, the prescribed run reproduces the true run through the recorded queries, by the germ agreement just proved. All tests for parts of size at least two must then hold. By iterated conditioning their joint probability is at most
\[
 \exp\left(-\lambda\sum_{i:r_i\ge2}r_i\right)\le e^{-\lambda n/2},
\]
since the unit parts contribute at most $m+1=n/2$. Summing over fewer than $2^n$ compositions gives the assertion.
\end{proof}

\begin{proof}[Proof of \eqref{eq:lower}]
Averaging over random seeds preserves the proposition's bound because the distribution of inputs is finite. If the uniform expected budget is $q$, truncate at $m=\lceil6q\rceil$ queries and give an arbitrary output on truncation. The probability of success on each input remains at least $1/2$ by Markov's inequality (for $q=0$ there is no truncation loss). Thus $d(\gamma)<nL\le C t^{-2}(1+q)^3$. Take $t=\gamma/2-\eps$ and the infimum over $q$.
\end{proof}

\section{Upper bounds by predicting which loss was played}\label{sec:game}

We first reduce optimization to max-regret and justify a finite-support minimax argument. The same argument will also apply to ordinary regret. We then estimate max-regret by counting the dates on which an independent loss exceeds the realized maximum at a comparator.

\subsection{Supporting slopes and the game}

For $f\in\Lip(W,X)$ the function
\begin{equation}\label{eq:extension}
 \widetilde f(v)=\inf_{w\in W}\{f(w)+p_X(v-w)\},\qquad v\in B,
\end{equation}
is finite, agrees with $f$ on $W$ and is $1$-Lipschitz for $p_X$. Joint convexity in $(v,w)$ and convexity of $W$ give convexity of $\widetilde f$. Norm continuity follows from boundedness of $X$. Hahn--Banach gives a supporting functional at every point. It is dominated by $p_X$, hence lies in $K=\overline X^{\,w^*}$ by separation. For an oracle on $W$ choose by a fixed rule from all supporting slopes in $K$ on $W$. This set is determined by the germ, since a supporting inequality valid nearby extends along every segment by convexity.

Use affine losses $\ell(w)=x(w)+b$ with $x\in K$ and $|b|\le3$. Write $M_T$ for the infimum over deterministic strategies choosing $w_t\in W$ before seeing $\ell_t$, of the worst-case value of
\begin{equation}\label{eq:game}
 \sum_{t=1}^T\ell_t(w_t)-T\inf_{u\in W}\max_{1\le t\le T}\ell_t(u).
\end{equation}
Following \cite{BGMM}, query once at an arbitrary $w_0$ and give the strategy the successive losses
\[
 \ell_t(u)=f(w_t)-f(w_0)+x_t(u-w_t)
\]
using the returned slopes $x_t$. The oscillation of $f$ is at most two, so the intercepts are admissible. Each $\ell_t$ minorizes $f-f(w_0)$ and touches it at $w_t$. Thus the best queried point has error at most \eqref{eq:game} divided by $T$. Any bound on $M_T/T$ strictly below $\eps$ gives a $T+1$ query bound by choosing a sufficiently close strategy.

\subsection{Compactification at one scale}\label{sec:compact}

In $[-1,1]^K$ let $P$ be the pointwise closure of the evaluations $p_w:x\mapsto x(w)$ for $w\in W$. This is compact and convex. Every $p\in P$ is affine and odd on $K$. Define
\[
 \rho=\sup_{p\in P}\inf_{w\in W}\|p-p_w\|_{\infty,K}.
\]
A \emph{ladder} of length $k$ and gap $s$ consists of $x_1,\ldots,x_k$ and $w_1,\ldots,w_k$ with a common cutoff $r$ such that
\begin{equation}\label{eq:ladder}
 x_i(w_j)\ge r+s\quad(i\le j),\qquad x_i(w_j)\le r\quad(i>j).
\end{equation}
With rows in $X$ a ladder of length $2^D$ witnesses $d(s)\ge D$. Test the row indexed by the first column of the upper half and continue by binary search. Also, any finite tree or ladder over $K$ at a gap strictly larger than $s$ transfers to $X$ at gap $s$, by approximating each row on the finite list of witnesses.

\begin{lemma}\label{lem:distance}
If $d(s)<\infty$, then $\rho\le s$.
\end{lemma}
\begin{proof}
Suppose $p\in P$ has distance greater than $b>s$ from the evaluations. For each $w$, symmetry gives some $x\in K$ with $p(x)-x(w)>b$. For every finite list of decisions there is one such row for the whole list. Indeed, on the simplex of mixtures of the list, the supremum of these differences over $K$ is lower semicontinuous and everywhere greater than $b$, since each mixture belongs to $W$. Its minimum exceeds $b$. Apply finite-dimensional minimax to the simplex and the closure of the bounded convex set of difference vectors, and approximate back using the strict inequality.

Let $\eta=(b-s)/4$. Recursively choose a common row $x_i$ for the decisions already chosen, then $w_i$ approximating $p$ within $\eta$ on $x_1,\ldots,x_i$. For $i=1$ use any row. Thus $x_i(w_j)>p(x_i)-\eta$ if $i\le j$, whereas $x_i(w_j)<p(x_i)-b$ if $i>j$. Pass to an infinite subsequence of paired indices with $p(x_i)$ in an interval of length $\eta$. We obtain arbitrarily long ladders over $K$ of gap $b-2\eta>s$, a contradiction.
\end{proof}

For every bounded continuation value $V$ depending on the current loss, we have
\begin{equation}\label{eq:minimax}
 \inf_{w\in W}\sup_\ell\{\ell(w)+V(\ell)\}
 \le \rho+\sup_{\mu}\left\{\inf_{w\in W}\E_\mu\ell(w)+\E_\mu V(\ell)\right\},
\end{equation}
where $\mu$ ranges over finitely supported probability laws on the allowed losses. Indeed on $P$ the payoff for each $\ell$ is continuous affine in $p$, using $p(x)+b$ in place of $\ell(w)$. The infimum of every finite mixture is unchanged by closure. For each finite list of losses, minimax gives a point in $P$ satisfying all the upper constraints given by the supremum on the right. The closed constraint sets have the finite intersection property, so one point works for all losses. Approximation by an actual decision costs at most $\rho$ up to arbitrary slack.

Apply \eqref{eq:minimax} by backward induction, starting with the terminal term of \eqref{eq:game}. Remaining payoffs after each stage depend only on the loss history, since past decisions enter only the stage costs. We obtain
\begin{equation}\label{eq:laws}
 M_T\le \rho T+\sup_{(\mu_t)}
 \E\left[\sum_{t=1}^T\inf_{w\in W}\E_{\mu_t}\ell(w)
             -T\inf_{u\in W}\max_{t\le T}\ell_t(u)\right].
\end{equation}
Here each $\mu_t$ depends on the preceding realized losses and $\ell_t$ is drawn from $\mu_t$. Each law has finite support, so the successor suprema in the iteration can be approached simultaneously at finitely many children. This also proves the same reduction with any bounded terminal term depending on the losses.

\subsection{The two draws}

Fix such laws. For each realized path choose $u\in W$ so that $z=\max_t\ell_t(u)$ is within $\eta>0$ of its infimum. Given the path, independently draw $\ell'_t$ from the law $\mu_t$ used at each date. Replacing each infimum of the one-step expectation by evaluation at $u$ bounds the expectation in \eqref{eq:laws} by
\begin{equation}\label{eq:positive}
 T\eta+\E\sum_{t=1}^T(\ell'_t(u)-z)_+
 =T\eta+\int_0^8 \E N_v\,dv,\qquad
 N_v=\#\{t:\ell'_t(u)\ge z+v\}.
\end{equation}
The range follows from $|\ell|\le4$.

Generate the joint law by sampling a binary tree of pairs of losses. At each node take two independent draws from the current law. Extend each child history by the corresponding draw and sample its subtree independently given the history. Fair independent bits select a path through the tree, giving $\ell_t$ and leaving the other draw as $\ell'_t$. Conditional on this whole tree, both candidates at a visited node are available before the next fair bit. The comparator and its maximum may still depend on all the bits.

For $a\in\N\cup\{0,\infty\}$ set
\[
 H_T(a)=k\log_2(2eT/k),\qquad k=\min\{a,T\},\qquad H_T(0)=0 .
\]
\begin{lemma}\label{lem:bet}
For $0<s<v\le8$ with $d(s)<\infty$,
\[
 \E N_v\le \log_2\!\left(2+\frac{16}{v-s}\right)+ H_T(d(s)).
\]
\end{lemma}
\begin{proof}
Round $z$ up to a grid point $r$ of mesh $(v-s)/2$ starting at $-4$, allowing at most $2+16/(v-s)$ choices. Write $g=(v+s)/2>s$. For a fixed $r$ a decision $u$ partially labels losses by
\[
 0\ \text{if }\ell(u)\le r,\qquad 1\ \text{if }\ell(u)\ge r+g .
\]
Leave the intermediate values unspecified. With the chosen $r$, every played loss has label zero and the other loss has label one at each counted date because $r+g\le z+v$.

We use the sequential covering argument based on the standard optimal algorithm \cite{RST10,RST}, in the expert form of \cite[Section~6.1]{DaGo}. For these partial binary labels an exception needs only a position, since the replacement label is forced. We construct at most
\[
 S=\sum_{j=0}^{\min(2T,d(s))}\binom{2T}{j}
\]
rules predicting both labels before each bit. Along each path, for every target $u$ at least one rule agrees on all its specified labels. Process the two candidate losses at each node in a fixed order. Keep a class of possible targets, initially $W$. Predict the label whose subclass has greater sequential depth at gap $g$ over $K$, breaking ties by a fixed rule, with empty depth $-1$. The initial depth is at most $d(s)$ by finite approximation. Each rule specifies a list of exception positions among the $2T$ positions. At an exception flip the prediction and restrict the class to the flipped subclass. At other positions leave the class unchanged. Continue arbitrarily on the empty class.

For a given target and path, take exceptions exactly when the default prediction disagrees with a specified label. The target survives each restriction. At every exception the depth drops strictly, since two subclasses of full current depth would join to a deeper tree at the present slope with lower cutoff $r-b$ for $\ell=x+b$. This proves the count. The list may be selected in hindsight because all lists of that size are present.

Give each rule for each grid point one unit of capital. When its predicted labels differ, it stakes its entire capital on the zero-labelled draw being played, doubling on a win and losing everything on a loss. Otherwise it abstains. Conditional on the tree each rule has expected final capital one. On every path some rule never loses and bets at least $N_v$ times. Thus $\E 2^{N_v}\le(2+16/(v-s))S$. Jensen's inequality gives the result since $\log_2 S\le H_T(d(s))$ by the binomial sum bound for $d(s)<T$ and $S\le2^{2T}$ otherwise.
\end{proof}

\subsection{Integrating the count}

\begin{proposition}\label{prop:integral}
For $0<s\le1$ with $d(s)<\infty$,
\begin{align}
 M_T&\le(\rho+s)T+C+8H_T(d(s)),\label{eq:one}\\
 M_T&\le(\rho+4s)T+C+\int_{4s}^8 H_T(d(v/4))\,dv .\label{eq:integral}
\end{align}
\end{proposition}
\begin{proof}
In \eqref{eq:positive} use $N_v\le T$ up to $s$, then Lemma~\ref{lem:bet} with this fixed $s$. The grid term integrates to at most $\int_0^8\log_2(2+16/u)\,du<\infty$. This gives \eqref{eq:one} by \eqref{eq:laws} as $\eta\downarrow0$. For \eqref{eq:integral} use the trivial bound up to $4s$ and then the lemma with scale $v/4$.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorems~\ref{thm:B} and \ref{thm:C}]
For $h=\eps-\rho-s>0$, \eqref{eq:one} gives
\begin{equation}\label{eq:h}
 \Qd(\eps)\le C(1+d(s))h^{-1}\log(e/h).
\end{equation}
Indeed take $T$ the ceiling of the right side with a large enough constant. For $d=d(s)\ge1$, $T/d$ is then between $C h^{-1}\log(e/h)$ and $3C h^{-1}\log(e/h)$, so $(C_0+8H_T(d))/T<h$ for the constant $C_0$ of \eqref{eq:one}. Absorb the initial query in the final constant. If $d(s)=0$ any point already has error at most $s$, since any pair of points separated by more than $s$ in $p_X$ would give depth one. Taking $s=\eps/4$ and using Lemma~\ref{lem:distance} proves \eqref{eq:upper}.

For the power bound we have $\rho=0$. Let $s\downarrow0$ in \eqref{eq:integral}. Put $v_0=4(A/T)^{1/p}$. The integral up to $v_0$ costs $O(Tv_0)$, as $H_T\le T\log_2(2e)$. On the remaining interval use monotonicity of $H_T$ (extended to real arguments) and $d(v/4)\le T(v_0/v)^p$ to bound the cost by
\[
 T v_0\int_1^\infty y^{-p}\log_2(2e y^p)\,dy .
\]
The integral is finite for $p>1$, giving $M_T/T\le C_p(A/T)^{1/p}+C/T$ and the stated query bound.

Finally suppose $\Qr(c\eps)<\infty$. Choose $s=\beta\eps$ with $2c<\beta<1/2$, or $2c<\beta<1$ if all depths at positive gaps are finite. By \eqref{eq:lower},
\[
 d(s)\le C_c\eps^{-2}(1+\Qr(c\eps))^3 .
\]
Lemma~\ref{lem:distance} gives $\rho\le s$ in general and $\rho=0$ in the second case. Thus $h$ is at least a positive multiple of $\eps$ depending only on $c$, and \eqref{eq:h} proves \eqref{eq:cubic}.
\end{proof}

\subsection{Ordinary regret and the finiteness criterion}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Proposition~\ref{prop:blocks} and truncation prove \textup{(i)} $\Rightarrow$ \textup{(ii)} for each stated class. The first-order proof of \eqref{eq:upper} gives \textup{(ii)} $\Rightarrow$ \textup{(iii)}, and the germ supplies first-order information.

For \textup{(iv)}, the payoff is
$\sum_t x_t(w_t)-\inf_{u\in W}\sum_t x_t(u)$.
If $d(\gamma)=\infty$, draw a uniform path of length $T$ in a shattered tree and use losses $-\sigma_t x_t\in X$. Any strategy has expected cumulative loss zero. By \eqref{eq:witness} the comparator has expected cumulative loss at most $-\gamma T/2$, since the predictable midpoints cancel in expectation. Hence \textup{(iv)} implies \textup{(ii)}.

Conversely assume \textup{(ii)}, so $\rho=0$. Use \eqref{eq:laws} with the ordinary terminal term and just linear losses in $X$. Choosing a near-optimal comparator for each path and drawing second losses as above bounds minimax regret by the supremum over paired trees of
\begin{equation}\label{eq:pairs}
 \E\sup_{u\in W}\sum_{t=1}^T \sigma_t(y_t-x_t)(u),
\end{equation}
where $(x_t,y_t)$ are the two candidates at the visited node, and $\sigma_t=1$ means that $x_t$ is played. Indeed the conditional expected loss at the comparator is represented by the other draw, and the comparator error tends to zero. This is the usual sequential symmetrization \cite{RST}.

For completeness, fix a grid of $q\ge2$ equal bins on $[-1,1]$ of width $a=2/q$. On the predictable tree of slopes $(y_t-x_t)/2\in X$, there are at most
\[
 N=\sum_{j=0}^{\min(T,d(a))}\binom Tj q^j
\]
predictable scalar trees in $[-1,1]$ such that for each path and $u$ one tree approximates every evaluation on that path within $2a$. As in Lemma~\ref{lem:bet}, predict a representative of the bin of greatest remaining depth at gap $a$. Prescribe exception dates and replacement bins, restricting the current class only on exceptions. Choose an exception when the target bin differs from the prediction by at least two positions. The bins are then separated by at least $a$, so depth drops. Fix bin endpoint conventions throughout.

For each scalar tree the signed sum has exponential moment at most $\exp(T\lambda^2/2)$ at parameter $\lambda$, by conditioning. Taking the maximum over $N$ trees bounds \eqref{eq:pairs} by $4aT+2\sqrt{2T\log N}$. For fixed $q$ the logarithm is $O_q(\log(T+1))$ for this pairing. Divide by $T$, let $T\to\infty$, and then let $q\to\infty$. This proves \textup{(iv)}.
\end{proof}

\section{Ordinary fat-shattering and Banach space geometry}\label{sec:ordinary}

We first exhibit the obstruction using coordinate functionals. We then identify the exact boundary on Banach unit balls and show that the failure of ordinary fat-shattering persists in that setting.

\subsection{Initial segments}

In $B=c_0$ let $s_j$ be the indicator of $\{1,\ldots,j\}$. Take $W$ to be the closed absolutely convex hull of the $s_j$ and $X=B_{\ell_1}$. The coordinate functionals give $x_i(s_j)=\mathbf1_{\{i\le j\}}$. Thus $d(1)=\infty$ by binary search, so \eqref{eq:lower} gives $\Qr(1/4)=\infty$.

Yet $\fat_\alpha\le4/\alpha^2$. Indeed, for $m$ fixed slopes shattered at margin $\alpha$ around midpoints $b_i$, independent uniform signs give
\begin{equation}\label{eq:stat}
 m\alpha\le\E\sup_{w\in W}\sum_{i=1}^m\sigma_i(x_i(w)-b_i)
 =\E\sup_j\left|\sum_{i=1}^m \sigma_i x_i(s_j)\right|\le2\sqrt m .
\end{equation}
For the last inequality write each $x_i$ as a mean of signed coordinate functionals and zero, using its absolute coefficients as probabilities and putting the remaining mass at zero. By convexity it suffices to prove the bound for fixed choices of these functionals. Order the nonzero choices by coordinate. Each sum for $s_j$ is a partial sum of at most $m$ independent signs in that order. The $L^2$ martingale maximal inequality gives the result.

The same obstruction already forces arbitrarily slow convergence on compact sets. Given any finite-valued function $R$ of the tolerance, use disjoint blocks of $N_j$ coordinates in $c_0$, with $\lambda_j=2^{-j}$. Let $W$ be the closed absolutely convex hull of the initial segments of each block multiplied by $\lambda_j$. This set is compact since truncating after block $j$ costs at most $\lambda_{j+1}$ in sup norm. The estimate \eqref{eq:stat} persists. Conditional on the signed coordinates, bound the square of the largest weighted partial sum by the sum of the squared block maxima. Their expected sum is at most $4m$. But $d(\lambda_j)\ge\lfloor\log_2 N_j\rfloor$. By \eqref{eq:lower} one can choose the $N_j$ so that $\Qr(\lambda_j/4)>R(\lambda_j/4)$ for every $j$. A finite net gives finite cost at each positive accuracy.

\subsection{Full dual balls}

Recall that a Banach space is superreflexive if every Banach space finitely representable in it is reflexive. Finite representability means that each finite-dimensional subspace admits linear embeddings with distortion arbitrarily close to one.

\begin{corollary}\label{cor:super}
For $W=B_B$ and $X=B_{B^*}$, the conditions of Theorem~\ref{thm:A} are equivalent to superreflexivity of $B$. If $B$ fails to be superreflexive, then $\Qr(\eps)=\infty$ for every $0<\eps<1/2$.
\end{corollary}
\begin{proof}
We use the tree-to-ladder theorem of Conant and Terry \cite[Definitions~1.2 and 1.4, Corollary~1.12]{CT}. For a $[0,1]$-valued function of two arguments, a sufficiently deep tree of gap $2\delta+\eta$ gives a ladder of any prescribed length with a common cutoff and gap $\delta$, for fixed $\delta,\eta>0$. Apply it to $(x,w)\mapsto(1+x(w))/2$ with $\delta=\eta=\gamma/6$. Together with binary search this shows, for any pairing here, that finiteness at all positive tree gaps is equivalent to bounded ladder lengths at every positive gap.

For the Banach space step, we use the triangular arrays of James \cite[Lemma~1, equation~(2)]{James72}. In any nonreflexive real Banach space $Y$, for every $0<\theta<1$ there exist $y_j\in B_Y$ and $u_i\in B_{Y^*}$ with
\begin{equation}\label{eq:james}
 u_i(y_j)=0\quad(i>j),\qquad u_i(y_j)=\theta\quad(i\le j).
\end{equation}
Suppose such a $Y$ is finitely representable in $B$. Fix $0<\gamma<\theta<1$. For any $n$ embed the span of the first $n$ columns into $B$ by a contraction whose inverse has norm at most $\theta/\gamma$. Transport the rows by the inverse, multiply by $\gamma/\theta$ and extend by Hahn--Banach. This yields ladders of gap $\gamma$ for all $n$. Thus $d(\gamma)=\infty$ for every $0<\gamma<1$, and \eqref{eq:lower} gives the stated impossibility by taking $\gamma>2\eps$.

Conversely, take ladders of length $n$ in $B$ at a fixed gap $\gamma>0$, with rows $x_i^n$, columns $w_j^n$ and cutoffs $r_n$. By diagonal extraction assume convergence of the cutoffs, all fixed-index entries and the norms of all finite rational combinations of the columns. The latter limits extend to real coefficients by the uniform bound on column norms. Quotient the resulting seminormed space of finite sequences by its kernel and complete it to a Banach space $Y$. The images $y_j$ of the coordinate vectors have norm at most one. The limiting entries in each row give a functional $u_i$ of norm at most one, by taking limits in the norm inequality for each finite combination. These rows and columns satisfy \eqref{eq:ladder} with cutoff $r=\lim r_n$ and gap $\gamma$.

The space $Y$ is finitely representable in $B$. For any independent finite list of finite combinations of the $y_j$, use the same combinations of the $w_j^n$. Norms of combinations of this list converge uniformly on the Euclidean coefficient sphere by equicontinuity. The limiting norm has positive minimum there, so distortion tends to one. Approximating a basis of any finite-dimensional subspace by vectors in the dense span incurs arbitrarily small additional distortion by the same sphere argument.

Finally, if $Y$ were reflexive, take a weak cluster subnet of the $y_j$ with limit $y$ and a weak-star cluster subnet of the $u_i$ with limit $u$. For each $i$ we have $u_i(y)\ge r+\gamma$, hence $u(y)\ge r+\gamma$. For each $j$ we have $u(y_j)\le r$, hence $u(y)\le r$. This contradiction finishes the proof.
\end{proof}

\begin{corollary}\label{cor:reflex}
There is a separable reflexive space $B$ whose full unit-ball pairing has $\fat_\alpha\le C/\alpha^2$ for all $\alpha>0$ but $\Qr(\eps)=\infty$ for every $0<\eps<1/2$.
\end{corollary}
\begin{proof}
By James \cite{James} there is a real nonreflexive Banach space $Y$ of Rademacher type two. Use the second-moment form of type two, equivalent by the Kahane--Khintchine inequality. For each $n$ use \eqref{eq:james} in this same $Y$ with $\theta_n=n/(n+1)$. Let $E_n$ be the span of its first $n$ columns and take
\[
 B=\left(\bigoplus_{n\ge1}E_n^*\right)_{\ell_2},
 \qquad B^*=\left(\bigoplus_{n\ge1}E_n\right)_{\ell_2}.
\]
Both spaces are separable and reflexive. In block $n$ transpose \eqref{eq:james} and reverse both orders. Explicitly, take $x_i=y_{n+1-i}$ and $w_j=u_{n+1-j}|_{E_n}$ in their respective blocks, zero elsewhere. Then $x_i(w_j)=\theta_n\mathbf1_{\{i\le j\}}$. Thus $d(\gamma)=\infty$ for every $0<\gamma<1$. For any $\eps<1/2$ choose $\gamma$ strictly between $2\eps$ and $1$ and apply \eqref{eq:lower}.

The reason to transpose is that type two is needed on the slope side. Summing the squared type inequalities in the blocks shows that $B^*$ has the type-two constant of $Y$ as an upper bound. Thus for $m$ slopes shattered at margin $\alpha$,
\[
 m\alpha\le\E\left\|\sum_{i=1}^m\sigma_i x_i\right\|_{B^*}
 \le C_Y\left(\sum_{i=1}^m\|x_i\|_{B^*}^2\right)^{1/2}\le C_Y\sqrt m .
\]
This proves the claim.
\end{proof}

\section{Signed paths and the sharp cubic comparison}\label{sec:paths}

We now construct the polytopes in Theorem~\ref{thm:C}. A path of length $D$ supplies $D$ binary tests. We give each test many alternative coordinates. This makes it hard to find a useful path deterministically. The randomized upper bound will use a different feature of the same paths. On any $m$ specified coordinates they realize only polynomially many patterns in $m$, regardless of $D$ and of the number of alternatives.

\subsection{A common family of polytopes}

Use a rooted tree of depth $D\ge1$. At each internal node place a separate group of $A\ge2$ coordinates, called letters. Its children correspond to ordered pairs $(i,j)$ of distinct letters of that group. The vector of a root-to-leaf path assigns $+1$ to $i$ and $-1$ to $j$ at each chosen pair and zero elsewhere. A \emph{signed path} is a path vector multiplied by one overall sign. Let $N$ be the total number of coordinates and let $P$ be the convex hull of all signed paths. For $0<\delta\le1/2$ set
\[
 C=(1-\delta)P,\qquad W_\delta=C+\delta\ball^N ,
\]
where $\ball^N=[-1,1]^N$. These are compact symmetric polytopes. We use $X=B_{\ell_1^N}$ throughout. The set $W_\delta$ has radius one and contains $P$.

Two observations about a signed path will be useful. A nonzero coordinate identifies a node, hence the whole route to that node. Once the overall sign is known this determines all the entries at earlier levels. At the node itself only two entries are nonzero.

Testing the first letter at each visited node and descending to $(1,2)$ or $(2,1)$ shows $d(2)\ge D$. Also
\begin{equation}\label{eq:diameters}
 \diam_\infty C\le2,\quad \diam_2^2 C\le8D,\qquad
 d(s)\le\frac{8D}{(s-2\delta)^2}\quad(s>2\delta).
\end{equation}
Indeed each path vector has Euclidean norm $\sqrt{2D}$. Replacing witnesses in $W_\delta$ by their core components gives a shattered tree in $C$ at gap $s-2\delta$. For its depth $k$ and a uniform path, \eqref{eq:witness} yields
\[
 \frac{k(s-2\delta)}2\le
 \E\sup_{v\in C}\ip{\sum_{t=1}^k\sigma_t x_t}{v}
 \le\sqrt{2Dk}.
\]
The midpoints disappear in expectation. The signed slopes are orthogonal in second moment and have Euclidean norm at most one.

\begin{lemma}[Deterministic queries]\label{lem:cancel}
Let $0<\theta<1/4$ and $A>(1+16/\theta)^D$. On any bounded convex domain in $\R^N$ containing the path vectors, fewer than $D$ deterministic germ queries cannot guarantee error $1-\theta$ for convex $1$-Lipschitz functions in the sup norm.
\end{lemma}
\begin{proof}
Pad to $D-1$ queries and include the output as point $D$. At each point we descend one level and add one affine piece. At stage $t$ let $E$ be the span of the points through this stage, with the sup norm. Restrict all the letter functionals of the current node to $E$. The dual unit ball has a $\theta/8$-net of size at most $(1+16/\theta)^D$, by packing disjoint balls of radius $\theta/16$ in dimension at most $D$. Thus two letters have half-difference $y_t=(e_i^*-e_j^*)/2$ of restriction norm at most $\theta/8$. Extend that restriction to a functional $z_t$ of norm at most $\theta/8$ by Hahn--Banach. Then
\[
 g_t=\frac{y_t-z_t}{1+\theta/8}
\]
has norm at most one and vanishes on $E$. Descend to $(i,j)$. On every continuing path vector $v$, $y_t(v)=1$, so $g_t(v)\ge1-\theta/4$.

Use the pieces $L_t(w)=-g_t(w)-(t-1)\theta/(4D)$, answering query $t$ with the germ of their maximum through $t$. At each earlier point $s<t$, $L_t$ is strictly below $L_s$, since both linear parts vanish there. This holds on a neighborhood by continuity. The final maximum therefore reproduces all the replies by induction, so it gives a single fixed objective for this deterministic algorithm. Its value at the output exceeds $-\theta/4$, while at the terminal path vector it is at most $-1+\theta/4$. The error exceeds $1-\theta/2$.
\end{proof}

\subsection{Sampling slopes on a path hull}\label{sec:sample}

\begin{lemma}\label{lem:sample}
Let $g_1,\ldots,g_m$ be independent copies of any random vector in $B_{\ell_1^N}$ with mean $G$, and let $\widehat G=m^{-1}\sum_i g_i$. Uniformly over $A,D$,
\[
 \E\sup_{\Delta\in C-C}|\ip{\widehat G-G}{\Delta}|
 \le C_0\sqrt{\log(2m)/m}.
\]
\end{lemma}
\begin{proof}
Replace the mean by an independent sample by Jensen's inequality. Interchange each pair independently with probability $1/2$, then use the triangle inequality and $C-C\subseteq2P$. It suffices to bound
$\E_\sigma\sup_{v\in P}|\sum_i\sigma_i g_i(v)|$
by $O(\sqrt{m\log(2m)})$ for any fixed $g_i$ of norm at most one. As in \eqref{eq:stat}, convexity reduces this to signed coordinate functionals and zero.

Mark all groups containing a sampled coordinate. A path either misses them all or has a deepest visited marked group, with at most $m$ possibilities. This group fixes the earlier route. At the group itself the ordered pair induces at most $(m+1)^2$ patterns on the observed letters, allowing an unobserved letter in either position. All other observed entries off the route or below that group vanish. Including the overall sign and the zero pattern, the signed path vectors give at most $2m(m+1)^2+1$ patterns. A linear functional attains its maximum over $P$ on one of the generators. Each pattern's signed sum has exponential moment at most $\exp(m\lambda^2/2)$, giving the claimed estimate by taking the maximum.
\end{proof}

\subsection{Smoothing in a cube}

We give the algorithm for a general nonempty compact convex core $C\subset\R^N$ with $\diam_\infty C\le2$ and $\diam_2^2 C\le 2M$, $M\ge1$. It uses queries in $C+\delta\ball^N$, $0<\delta\le1/2$. Let $f$ be convex and $1$-Lipschitz in the sup norm there and use \eqref{eq:extension} on $\R^N$ for the analysis. We keep the notation $f$ for this extension.

Smooth by a vector $Z$ of independent coordinates with density
\[
 r(t)=\delta^{-1}\cos^2\left(\frac{\pi t}{2\delta}\right)\mathbf1_{\{|t|\le\delta\}}.
\]
Put $F(w)=\E f(w+Z)$ and $G(w)=\nabla F(w)$. Almost everywhere differentiability of $f$ and dominated convergence give $G(w)=\E\nabla f(w+Z)$. For $w\in C$ the shifted point is interior almost surely, so the oracle slope there is unique almost surely. We have $|F-f|\le\delta$, $\|G\|_1\le1$ and
\begin{equation}\label{eq:grad}
 \|G(w)-G(a)\|_1\le(\pi/\delta)\|w-a\|_2 .
\end{equation}
Indeed the weak derivative of $\sqrt r$ has $L^2$ norm $\pi/(2\delta)$. For the product density $p$, the partial derivatives of $\sqrt p$ have the same norm and are orthogonal since $\int\sqrt r\,(\sqrt r)'=0$. Integrating the directional derivative along a translation by $h$ gives
$\|\sqrt p(\cdot+h)-\sqrt p\|_2\le\pi\|h\|_2/(2\delta)$.
Factor the difference of densities and use Cauchy--Schwarz to bound its $L^1$ norm by twice this quantity. Integration against $\nabla f$ proves \eqref{eq:grad}.

The key estimate uses two different norms. When $w$ stays close to a center $a$ in sup norm we only need to control the gradient change along the next step $\Delta$. For $\|w-a\|_\infty\le 2\lambda$, $\|\Delta\|_\infty\le2$, $\|\Delta\|_2\le R$, and any $s>0$,
\begin{equation}\label{eq:direction}
 \ip{G(w)-G(a)}{\Delta}\le\frac{4\lambda}{s}+\frac{\pi s R}{\delta}.
\end{equation}
In fact convexity at $w$ and Lipschitz continuity give
\[
 s\ip{G(w)}{\Delta}\le F(w+s\Delta)-F(w)
 \le F(a+s\Delta)-F(a)+4\lambda .
\]
Along $a+t\Delta$ the derivative differs from $\ip{G(a)}{\Delta}$ by at most $2\pi tR/\delta$ by \eqref{eq:grad}. Integrating proves \eqref{eq:direction}. The auxiliary point $a+s\Delta$ is used only in the proof.

\subsection{The projected algorithm}

Suppose $0<b\le1/4$ and that an average of $m$ independent copies of any slope distribution in $B_{\ell_1^N}$ estimates its mean to expected error at most $b$ in the seminorm $\sup_{\Delta\in C-C}|\ip{\cdot}{\Delta}|$.

\begin{proposition}\label{prop:algorithm}
With $O(m b^{-4}\delta^{-1}M^{1/3})$ supporting-slope queries in $C+\delta\ball^N$ and finitely many random bits, one can output $\bar a\in C$ satisfying
\[
 \E f(\bar a)-\min_{u\in C} f(u)\le6b+2\delta.
\]
\end{proposition}
\begin{proof}
We first use continuous shifts. A projected iteration of step size $\eta$ has a movement bound $R=2\sqrt\eta$. To make \eqref{eq:direction} at most $b$ we can then take $\lambda$ proportional to $b^2\delta/\sqrt\eta$. The two terms driving the iteration count will be $M/\eta$ from projection and $1/\lambda$ from moving the center. We balance their dependence on $M$ by choosing
\[
 \eta=M^{2/3},\qquad R=2\sqrt\eta,\qquad
 s=\frac{b\delta}{2\pi R},\qquad \lambda=\frac{bs}{8}.
\]
Use $J=\lceil2/(b\lambda)\rceil$ epochs of $L=\lceil2/b\rceil$ updates each, with $T=JL$. Start from any $a_1,v_1\in C$. In epoch $j$, keep $a_j$ fixed and repeat the following steps, numbering the updates $t=1,\ldots,T$ across all epochs.
\begin{enumerate}
\item Set $w_t=(1-\lambda)a_j+\lambda v_t$. Draw $m$ fresh shifts and let $g_t$ be the average of the returned slopes at the shifted points $w_t+Z$.
\item Use Euclidean projection to set $v_{t+1}=\operatorname{proj}_C(v_t-\eta g_t)$.
\end{enumerate}
Let $a_{j+1}$ be the mean of the $w_t$ in this epoch. Carry $v_{t+1}$ through the epoch boundary. Output $\bar a=J^{-1}\sum_{j=1}^J a_j$.

\paragraph{Controlling movement.}
Put $\Delta_t=v_t-v_{t+1}$. Comparing the projection objective with its value at $v_t$ gives
\[
 \|\Delta_t\|_2^2\le 2\eta\ip{g_t}{\Delta_t}\le4\eta
\]
since $\|g_t\|_1\le1$. Thus \eqref{eq:direction} applies with this $\Delta_t$. The expected supremum bound on the sampling error applies even to the direction selected using the samples. Conditional on the past before update $t$ this gives
\[
 \E_t\ip{g_t}{\Delta_t}
 \le\E_t\ip{G(a_j)}{\Delta_t}+2b .
\]
For every $u\in C$, the variational inequality for projection yields
\[
 \ip{g_t}{v_t-u}
 \le \frac{\|v_t-u\|_2^2-\|v_{t+1}-u\|_2^2}{2\eta}
       +\ip{g_t}{\Delta_t}.
\]
The squared distances telescope over all updates. Within each epoch the sum of the terms $\ip{G(a_j)}{\Delta_t}$ is at most two, since the gradient is fixed and the sum of the steps is a difference of points in $C$. As $\E_t g_t=G(w_t)$ and $v_t$ is fixed before sampling, we obtain
\begin{equation}\label{eq:regret}
 \frac1T\E\sum_t\ip{G(w_t)}{v_t-u}
 \le\frac{M}{\eta T}+\frac2L+2b\le4b .
\end{equation}
Here $J\ge M^{1/3}/b$.

\paragraph{Moving the center.}
By convexity at $w_t$, tested at $u$ and $a_j$,
\begin{align*}
 \ip{G(w_t)}{v_t-u}
 &=\ip{G(w_t)}{w_t-u}
   +\frac{1-\lambda}{\lambda}\ip{G(w_t)}{w_t-a_j}\\
 &\ge F(a_j)-F(u)+\frac{F(w_t)-F(a_j)}{\lambda}.
\end{align*}
Average over the epoch, using $F(a_{j+1})\le L^{-1}\sum_{t\text{ in }j} F(w_t)$. The center differences telescope over epochs, and $F$ oscillates by at most two on $C$. By \eqref{eq:regret} and convexity,
\[
 \E F(\bar a)-F(u)\le4b+\frac{2}{\lambda J}\le5b .
\]

\paragraph{Finite random bits.}
To discretize the shifts we use supporting inequalities, since the sampled slopes themselves can jump. Put $h=b\lambda/8$. Choose a finitely supported dyadic law in the open cube coupled to $Z$ by a random vector $Z'$ with $\E\|Z'-Z\|_\infty\le h$. Round to an interior grid within $h/2$ and approximate its probabilities to total variation at most $h/(4\delta)$. At $w+Z'$ use a fixed choice of supporting slope. This slope supports the extension on $\R^N$ by interiority and convexity on segments. Denote its mean by $G'(w)$.

For $w\in C$ and $y\in\R^N$, apply the supporting inequality at the coupled point $y+Z$ and take expectations. The two displacement errors cost at most $h$ each, giving
\[
 F(y)\ge F(w)+\ip{G'(w)}{y-w}-2h .
\]
Taking $y=w+s\Delta$ gives \eqref{eq:direction} with $G'(w)$ in place of $G(w)$, the original $G(a)$ at the center, and an extra $2h/s$. Thus \eqref{eq:regret} holds with $G'(w_t)$ on the left and an extra $2h/s$ on the right. The two tests for moving the center cost a further $2h/\lambda$. Together these additions are below $b$. Finally $|F-f|\le\delta$ and $mJL=O(m b^{-4}\delta^{-1}M^{1/3})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}\textup{(a)}]
Set $\alpha=c\eps$, $\delta=\alpha/32$, $b=\alpha/64$ and choose $A=130^D$. By \eqref{eq:diameters} and $d(2)\ge D$, we have $d(1)=\Theta(D)$. Lemma~\ref{lem:cancel} with $\theta=1/8$ gives $\Qd(\eps)\ge D$, and \eqref{eq:lower} at gap one gives $\Qr(\alpha)=\Omega(D^{1/3})$.

Deterministic projected subgradient descent on $C$ has error at most $\sqrt{8D/T}$ in $T$ queries. Indeed with step $\sqrt{8D/T}$, expand the squared distance to a comparator after each step, use nonexpansiveness of projection and $\|g_t\|_2\le1$, and average the supporting inequalities. The minimum on $C$ is within $\delta$ of the minimum on $W_\delta$. This proves $\Qd(\eps)=O_\eps(D)$.

For the randomized upper bound use Lemma~\ref{lem:sample} with $m$ depending only on $\alpha$ and Proposition~\ref{prop:algorithm} with $M=4D$. The expected error on $W_\delta$ is at most $6b+3\delta<\alpha/3$. Markov's inequality gives the required success probability in $O_\alpha(D^{1/3})$ queries.
\end{proof}

\section{At equal tolerance}\label{sec:equal}

The same path hull gives a different separation when the target error is very close to its radius. The origin is then good enough unless a minimizer nearly saturates the Lipschitz bound. In the latter case, the slopes of the few supporting planes used in one trial must concentrate on a common path. A random query with very small entries can locate a long enough prefix to improve the value at the origin.

Use $U=W_{1/2}=(P+\ball^N)/2$ from Section~\ref{sec:paths}. Put
\[
 K_0=1000D,\qquad \sigma=K_0^{-3D},\qquad
 \tau=K_0^{-6D},\qquad \kappa=K_0^{-2D}.
\]
We include an extra factor so that the normalization of the whole domain can be fixed independently of this block.

\begin{lemma}\label{lem:correction}
Let $Y$ be a compact convex set containing the origin in a Banach space, and equip $U\times Y$ with the maximum of the two norms. Suppose a convex $1$-Lipschitz objective has a minimizer $(u_*,y_*)$ with $\|y_*\|\le1/2$. There is an algorithm using at most $337$ first-order queries, all at points $(q,0)$, that attains error $1-\tau$ with probability at least $2/3$ and has expected error at most $1-\tau$.
\end{lemma}
\begin{proof}
Query the origin and subtract its value. Keep the origin as a candidate. If $-f_*\le1-\tau$ for $f_*=\min f$, this suffices. The algorithm runs the same trials in all cases. To analyze the remaining case suppose
\[
 1-\tau<-f_*\le1 .
\]
Write $u_*=(\E V+z)/2$ with $V$ a random signed path and $\|z\|_\infty\le1$. This law, used only in the proof, will relate all the slopes encountered by the algorithm.

\paragraph{A common constraint on slopes.}
Consider any affine minorant with slope $(g,h)$ satisfying $\|g\|_1+\|h\|\le1$ and intercept at least $-\eta$. Evaluation at the minimizer gives $-g(u_*)-h(y_*)>1-\tau-\eta$. Since $-g(z)-2h(y_*)\le1$, it follows that
\begin{equation}\label{eq:deficit}
 \E[1+g(V)]\le2(\tau+\eta).
\end{equation}
For a signed path $v$, the nonnegative quantity $1+g(v)$ equals $1-\|g\|_1$ plus the absolute mass of $g$ outside the support of $v$ and twice the absolute mass on entries where $g_i v_i>0$.

Call a supporting affine minorant with the above slope bound \emph{near} if its intercept is at least $-32\tau$. A support returned at $(q,0)$ has intercept at least $-2\|q\|_\infty$. Near supports include one at the origin and have $\|g\|_1\ge1-66\tau$ by \eqref{eq:deficit}. Number the groups by level $1,\ldots,D$ starting at the root. Let $r$ be the least level such that every near support has absolute block slope mass at least $1/2$ on levels through $r$. Such $r$ exists. The algorithm needs neither $r$ nor the minimizer.

\paragraph{Finding a useful node.}
Independently choose fair signs on all coordinates and use them to form a probe $q$ with amplitude
\[
 a_l=\sigma K_0^{\,l-D}
\]
on level $l$. Query at $(q,0)$. We claim that with probability at least $1/24$ the returned block slope has a coordinate of magnitude greater than $\kappa$ at some level at least $r$.

Fix a near support with less than $1/2$ mass before $r$, using minimality of $r$. By \eqref{eq:deficit} there is a path with deficit at most $66\tau$, so at least $2/5$ mass of its slope $g$ lies on at most $2D$ coordinates at levels $\ge r$. Thus the standard deviation of $g(q)$ is at least $2a_r/(5\sqrt{2D})$. Its fourth moment is at most three times the variance squared, by expanding the sign sum. Paley--Zygmund applied to the square at half its mean, followed by symmetry, gives
\[
 \Prob\{g(q)\ge a_r/(5\sqrt D)\}\ge1/24 .
\]
On this event the returned block slope $g'$ satisfies
\[
 g'(q)\ge f(q,0)\ge a_r/(5\sqrt D)-32\tau ,
\]
using its supporting inequality at the origin and the fixed minorant. Levels before $r$ contribute at most $a_r/K_0$. Hence the mass of $g'$ from $r$ onward is at least $a_r/(10\sigma\sqrt D)$. The probe support has intercept at least $-2\sigma$, so all but $2(\tau+2\sigma)$ of the mass lies on some path by \eqref{eq:deficit}. The claim follows since
\[
 \frac{a_r}{10\sigma\sqrt D}\ge\frac{K_0^{1-D}}{10\sqrt D}
 >2D\kappa+2(\tau+2\sigma).
\]

\paragraph{Completing the path information.}
Choose a deepest coordinate above this threshold in absolute value, and let $l$ be its level. If none exists, end this trial. The node determines the route to it. Try each of the two overall signs separately. For each sign, mark the nonzero entries along the route strictly before $l$ with the corresponding path signs. Begin with no marks in the selected node itself.

Make up to three correction queries per sign. At each query put $16\tau$ times the marked signs on the marked entries and zero elsewhere. Record the value. If it is at most $-2\tau$, the trial succeeds. Otherwise mark a previously unmarked letter at the selected node of largest absolute returned slope among those still unmarked, assigning the opposite sign to that slope. Break ties arbitrarily and stop if no such letter is available. All probes and corrections belong to the half cube in $U$.

On the event proved above, one of the sign trials succeeds. Indeed take the probe support and all at most six correction supports in this transcript. The latter are near. Sum \eqref{eq:deficit} under the same law of $V$ to obtain a single signed path $v$ on which the sum of their deficits is at most
\[
 2(\tau+2\sigma)+6\cdot66\tau<\kappa.
\]
Thus the selected coordinate lies on $v$. Consider the trial with the true overall sign of $v$. Its initial marks are correct. Inductively, at a failed correction with block slope $g$ and query vector $q'$, we have $g(q')\ge f(q',0)>-2\tau$. As the marks agree with $v$, the mass on them is at most $1/8+2\kappa$, by the deficit bound on wrong signs. Since $l\ge r$, at least $1/2$ mass lies through level $l$. Except for at most $\kappa$ off the path, the remaining mass through $l$ lies on at most two unmarked path entries at the selected node. One has magnitude greater than $1/8$. The largest unmarked letter there must therefore be on the path and have the correct recovered sign. After two additions another failure is impossible.

Use $48$ independent trials and return the best candidate including the origin. The total is at most $1+48(1+6)=337$ queries. When needed, a correction succeeds except with probability at most $(23/24)^{48}<1/3$. Since the error at the origin is at most one and a successful correction saves at least $2\tau$, the expected error bound follows as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}\textup{(b)}]
Take $A>(1+16/\tau)^D$ and $R=\eps/(1-\tau)$. Use
\[
 W=[-1,1]\times R U .
\]
The radius is one, and Lemma~\ref{lem:cancel} with $\theta=\tau$ gives $\Qd(\eps)\ge D$ by using objectives $R f(w/R)$ in the second factor alone. A germ at a projected query determines the germ of the lifted function.

For the randomized algorithm take an $\eps/2$-net of the interval. At each net point $a$ apply Lemma~\ref{lem:correction} to
$(q,y)\mapsto f(a+Ry,Rq)/R$ with $Y=([-1,1]-a)/R$. The slopes of the original function give admissible slopes after this change of variables. For a net point nearest to the first component of a minimizer, the transformed minimizer has $|y_*|\le1/2$. Its run suffices, since we retain the best value across all runs. The total cost is $O(1/\eps)$ independent of $D$.
\end{proof}

\section{Two comparisons on fixed compact sets}\label{sec:fixed}

So far the polytopes could vary with the tolerance. We now put blocks on disjoint coordinates in $c_0$, always with $X=B_{\ell_1}$. In both constructions all factors are compact and their radii tend to zero, so the product is compact in the sup norm. A function depending on a single block transfers its query lower bound to the product by projection.

\begin{corollary}\label{cor:free}
Given any nondecreasing finite-valued $H:\N\cup\{0\}\to\R$, there is a compact convex symmetric $W\subset c_0$ of radius one such that
\[
 \Qd(\eps_j)>H(\lceil\Qr(\eps_j)\rceil),\qquad \eps_j=8^{-j},\quad j\ge1 .
\]
\end{corollary}
\begin{proof}
Use $[-1,1]$ and successive blocks $R_j U_j$ as in the proof of Theorem~\ref{thm:C}\textup{(b)} with $\eps=\eps_j$. Before choosing block $j$, take an $\eps_j/2$-net of the earlier product including the interval, of size $M_j$. Choose depth $D_j>H(337M_j)+j$ and then the alphabet as above. The tail after $j$ has radius below $\eps_j/2$. Thus the earlier net with zero tail serves for the entire complementary factor in the preceding proof. Lemma~\ref{lem:correction} gives $\Qr(\eps_j)\le337 M_j$, while $\Qd(\eps_j)\ge D_j$.
\end{proof}

For comparison, the cubic power can hold at \emph{every} sufficiently small accuracy on another single domain. The next example arranges for many blocks to be relevant at any one accuracy, with the logarithms of the costs determined by the last relevant blocks.

\begin{proposition}\label{prop:fixed}
There is a compact convex symmetric $W\subset c_0$ of radius one for which, as $\eps\downarrow0$,
\[
 \frac{1}{\exp(1/\eps)}
 \left(\log_2 d(2\eps),\,\log_2\Qd(\eps),\,\log_2\Qr(\eps)\right)
 \longrightarrow (1,1,1/3).
\]
\end{proposition}
\begin{proof}
Use an interval $[-1,1]$ and blocks indexed by $i\ge16$. With the signed path hull $P_i$ of Section~\ref{sec:paths}, put
\[
 D_i=2^i,\quad A_i=(32i)^{D_i},\quad
 \rho_i=\frac1{\log i},\quad\delta_i=e^{-\sqrt i},\qquad
 W_i=\rho_i P_i+\delta_i\ball^{N_i}.
\]
The number $N_i$ of coordinates is $A_i\sum_{k=0}^{D_i-1}(A_i(A_i-1))^k$, so $\log N_i=O(4^i\log i)$. Let $W=[-1,1]\times\prod_{i\ge16}W_i$.

Write $j=\lfloor\exp(1/\eps)\rfloor$, $l=\log j$, and set
\[
 I=\lfloor j(1-1/l)\rfloor,\quad J=\lceil j(1+1/l)\rceil,\quad
 h=\frac{1}{100l^3}.
\]
For large $j$,
\begin{equation}\label{eq:bracket}
 \rho_I(1-1/I)>\eps+4h,\qquad \rho_{J+1}+\delta_{J+1}<\eps-4h .
\end{equation}
Indeed $\eps$ lies between $1/\log(j+1)$ and $1/\log j$, while $\rho_I$ and $\rho_{J+1}$ differ from $1/l$ by $(1+o(1))l^{-3}$ in opposite directions.

\paragraph{Lower bounds.}
Block $I$ alone witnesses depth $D_I$ at gap $2\rho_I>2\eps$. Lemma~\ref{lem:cancel} at $\theta=1/I$ on the rescaled block gives $\Qd(\eps)\ge D_I$. Applying \eqref{eq:lower} at gap $2\rho_I$ gives
$1+\Qr(\eps)\ge c_0(h^2D_I)^{1/3}$. Since $I=j+o(j)$, these give the required lower estimates.

\paragraph{The finite product used for queries.}
Keep the interval and the factors through $J$, setting all later coordinates to zero. Put $\delta=\delta_J/2$. In this finite product form a core $C$ with interval $[-1+\delta,1-\delta]$ and factors
\[
 C_i=
 \begin{cases}
 \rho_i P_i,&\delta_i\le h,\\
 \rho_i P_i+(\delta_i-\delta)\ball^{N_i},&\delta_i>h .
 \end{cases}
\]
The core plus a cube of radius $\delta$ fits in the finite product. Every point of that product is within $h$ of the core, and by \eqref{eq:bracket} every point of $W$ is within $\eps-4h$ of the embedded core.

Let $N_0$ count the interval coordinate and the coordinates of blocks with $\delta_i>h$. The latter indices satisfy $i<\log^2(1/h)=O((\log\log j)^2)$, so $\log N_0\le\exp(O((\log\log j)^2))=o(j)$. Consequently $\diam_\infty C\le2$ and
\[
 \diam_2^2 C\le 4N_0+8\sum_{i=16}^J \rho_i^2 D_i=:2M,\qquad M=2^{j+o(j)}.
\]
Projected subgradient descent to error $h$ on $C$ uses $O(M/h^2)$ queries. Replacing witnesses of a gap-$2\eps$ tree by their core approximations leaves gap at least $8h$. The second-moment argument of \eqref{eq:diameters}, with slopes restricted to the finite coordinates, gives $d(2\eps)=O(M/h^2)$ as well.

\paragraph{Randomized queries.}
For $m$ independent samples from any distribution on the finite dual unit ball, the expected error of the sample mean on $C-C$ is bounded by
\[
 C_1\left(\sqrt{N_0/m}+J\sqrt{\log(2m)/m}\right).
\]
Indeed, on the first group of $N_0$ coordinates use its Euclidean diameter $2\sqrt{N_0}$ and the second-moment bound $1/m$ on the squared Euclidean estimation error. Sum Lemma~\ref{lem:sample} over the remaining blocks, using $\rho_i\le1$ and the same proof for $P_i$.

Take $b=h/64$. A sample count $m=\lceil C_2(N_0+J+1)^4 b^{-4}\rceil$ for a sufficiently large constant makes this error at most $b$. Apply Proposition~\ref{prop:algorithm} to the restriction to the finite product, using the restricted supporting slopes from the original oracle. Its expected error against the core is at most $6b+2\delta<h/3$ for large $j$. Thus Markov's inequality gives error at most $h$ against the core with probability at least $2/3$, which suffices on $W$. Since $m$, $1/b$ and $1/\delta$ are all $2^{o(j)}$, the query count is at most $2^{j/3+o(j)}$. This proves the limit.
\end{proof}

\paragraph{Two open questions.}
For which constants $c$ does \eqref{eq:cubic} hold uniformly? Even for compact sets our arguments leave a gap between $c<1/2$ and failure at $c=1$. A second question concerns deterministic algorithms alone. Are there universal $c\in(0,1/2)$ and $C<\infty$ such that $d(\gamma)\le C(1+\Qd(c\gamma))$ for all normalized pairings and gaps? Lemma~\ref{lem:cancel} exploits many alternatives at each node. Sequential shattering by itself gives just two.

\end{document}